\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\T}{\mathcal T}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Supp}{\operatorname{Supp}}
\title{A matrix description of Roggenkamp's\\ Grothendieck group}
\author{Mohit Dutta\\\small Independent Researcher, Kolkata, India}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Problem 4.56 of the Kourovka Notebook asks for a description of a Grothendieck group associated with locally free presentations over a module-finite algebra. We describe this group in terms of stable classes of locally free modules and a group of injective matrices over a central localization. In particular, we obtain a short exact sequence and a criterion for equality of two classes that retains information about the presentation maps, not just their kernels. The cancellation theorem of Baidya then gives an affirmative answer to the kernel-isomorphism version of part (b) of Roggenkamp's problem. The literal equality of the kernels as submodules, however, is false, even over the integers.
\end{abstract}
\normalsize

\section{Introduction}
Consider the quotient maps from $\mathbb Z$ onto $\mathbb Z/2\mathbb Z$ and $\mathbb Z/3\mathbb Z$. Their kernels are isomorphic, but the two quotients have different classes in the Grothendieck group of finite abelian groups. This elementary example suggests that the isomorphism class of the kernel alone cannot be expected to describe the group in Roggenkamp's Problem 4.56. The inclusion of the kernel into the free module matters as well.

We work with a commutative Noetherian ring $R$ with identity and a unital $R$-algebra $A$ which is finite as an $R$-module. The scalar action is central. All modules are right modules; the left-module formulation follows by replacing $A$ by its opposite algebra. We may assume $A\ne 0$, since otherwise the group in question is trivial. Write $F_n=A^n$, using column vectors. A finite $A$-module $P$ is called locally free of rank $n$ if $P_{\mathfrak m}\cong A_{\mathfrak m}^{n}$ for every $\mathfrak m\in\Max R$.

In the notation of \cite[Problem 4.56]{Kourovka}, let $\T$ be the class of modules admitting an exact sequence
\begin{equation}\label{eq:presentation}
0\longrightarrow P\xrightarrow{i}F_n\xrightarrow{p}U\longrightarrow 0,
\end{equation}
where $P$ is locally free of rank $n$. Let $G(\T)$ be generated by the isomorphism classes of objects of $\T$, with the relation $[V]=[U]+[W]$ for each short exact sequence $0\to U\to V\to W\to 0$ in $\T$.

Roggenkamp's question, posed in the fourth issue of the Notebook (1973), has two parts. The first asks for a description of $G(\T)$ and, in particular, a criterion for $[U]=[V]$. The second asks whether this equality, for quotients of a common free module of rank $n>\dim\Max R$, forces the kernels of the quotient maps to be equal. We distinguish equality as submodules from isomorphism as $A$-modules: the former fails, whereas the latter follows from cancellation theory.

The construction below separates the stable class of $P$ from the additional information contained in $i$. It works even when an injective square matrix over the chosen localization need not be invertible. This last point is relevant for a general module-finite algebra, as opposed to the usual setting of orders over domains.

\section{The matrix invariant and main results}
Let $C(A)$ be the set of locally free modules of constant rank modulo stable isomorphism, where
\[
P\sim Q\quad\Longleftrightarrow\quad P\oplus F_r\cong Q\oplus F_s
\quad\text{for some }r,s\geq 0.
\]
Direct sum makes $C(A)$ an abelian group, as will follow from Lemma~\ref{lem:local}. Denote the class of $P$ by $[P]_{\mathrm{st}}$.

Let $S\subseteq R$ consist of the scalars acting injectively on $A$ and put $B=S^{-1}A$. We identify $A$ with its image in $B$. A subscript $S$ denotes localization, and a \emph{frame} for a locally free module $P$ of rank $n$ means a $B$-isomorphism $b:B^n\to P_S$.

Define $D(A)$ as the abelian group generated by symbols $d(M)$ for injective square matrices $M$ over $B$, subject to the relations
\begin{align}
 d(MN)&=d(M)+d(N),& d(M\oplus N)&=d(M)+d(N),\label{eq:mult}\\
 d(W)&=0 &&(W\in\GL_n(A)).\label{eq:integral}
\end{align}
The product relation is imposed when the matrices have the same size; the direct sum relation allows arbitrary sizes. The empty matrix has class zero. In particular, $d(M^{-1})=-d(M)$ whenever $M$ is invertible over $B$.

It is important not to require all the generators to be invertible. For example, let $R=k[t]_{(t)}$ and $A=R\times k$, where the scalar action on the second factor is through reduction modulo $t$. Here $S=R^\times$ and $B=A$. Multiplication by $(t,1)$ is injective, but not surjective.

\begin{theorem}\label{thm:sequence}
There is a short exact sequence of abelian groups
\begin{equation}\label{eq:main}
0\longrightarrow D(A)\xrightarrow{w}G(\T)\xrightarrow{q}C(A)\longrightarrow 0.
\end{equation}
For a presentation \eqref{eq:presentation}, $q([U])=[P]_{\mathrm{st}}$. If $M$ has size $n$ and $s\in S$ clears its denominators, then
\[
w(d(M))=[\coker(sM:F_n\to F_n)]-[\coker(sI_n:F_n\to F_n)].
\]
The extension in \eqref{eq:main} is described explicitly by the group of triples constructed in Section~\ref{sec:triples}.
\end{theorem}

\begin{theorem}\label{thm:comparison}
Suppose $U,V\in\T$ have presentation injections $i:P\to F_n$ and $j:Q\to F_m$. Then $[U]=[V]$ if and only if, after adding identity summands to the two injections to reach a common rank $\ell$, there is an isomorphism $h:P\to Q$ of the stabilized sources such that
\begin{equation}\label{eq:criterion}
d(i_S b)=d(j_S h_S b)
\end{equation}
for a frame $b:B^\ell\to P_S$. Here the notation $P,Q,i,j$ refers to the stabilized objects. If the test holds for one choice of frame and isomorphism at that rank, it holds for every such choice.
\end{theorem}
The criterion is a presentation in terms of projective modules and matrices; it is not a claim that equality in $D(A)$ is decidable in general. In the special case in which every injective square matrix over $B$ is invertible, the matrix group is the usual stable general-linear abelianization of $B$ modulo the image from $A$. Thus the construction is related to the familiar $K_1$ quotient, but the definition above also allows noninvertible injections.

\section{Local freeness and the existence of frames}
\begin{lemma}\label{lem:local}
Every locally free module $P$ of rank $n$ is projective, admits a frame, and has a locally free complement in a finite free module.
\end{lemma}
\begin{proof}
Since $A$ is finite over the Noetherian ring $R$, every finite $A$-module is finitely presented: the kernel of a finite free presentation is finite over $R$, hence over $A$. Choose a finite free surjection $E\to P$. The induced map
\[
\Hom_A(P,E)\longrightarrow\End_A(P)
\]
commutes with localization at maximal ideals of $R$. The identity of $P$ belongs to the image locally, because each $P_{\mathfrak m}$ is free. Its image in the cokernel is therefore zero globally. This gives a splitting and proves projectivity.

To construct a frame, put $R'=S^{-1}R$. The zero divisors on the finite $R$-module $A$ form the union of the finitely many associated primes of $A$. Prime avoidance shows that every prime disjoint from $S$ is contained in one of these associated primes. Consequently $R'$ is semilocal. At every maximal ideal $\mathfrak a$ of $R'$, the module $(P_S)_{\mathfrak a}$ is free of rank $n$ over $B_{\mathfrak a}$, by further localization from a maximal ideal of $R$.

For each such $\mathfrak a$, choose a basis of $P_S/\mathfrak a P_S$ over $B/\mathfrak a B$. By the Chinese remainder theorem, these finitely many bases can be lifted simultaneously to a list of $n$ elements of $P_S$. They define a map $B^n\to P_S$ which is surjective at each maximal ideal by Nakayama's lemma. After localization and a choice of basis, the map is a surjective endomorphism of a Noetherian module and is hence injective as well. Its kernel and cokernel vanish globally, yielding the required frame.

Finally, choose a projective complement $Q$ with $P\oplus Q\cong F_l$. For a maximal ideal $\mathfrak m$ of $R$, reduction modulo $\mathfrak m R_{\mathfrak m}$ gives
\[
(A_{\mathfrak m}/\mathfrak m A_{\mathfrak m})^n\oplus Q_{\mathfrak m}/\mathfrak m Q_{\mathfrak m}
\cong (A_{\mathfrak m}/\mathfrak m A_{\mathfrak m})^l.
\]
Modules over the finite-dimensional residue algebra appearing here have finite length. Krull--Schmidt cancellation shows that the reduction of $Q_{\mathfrak m}$ is free of rank $l-n$. The inequality $l\geq n$ follows by considering a nonzero residue algebra, which exists because $A\ne 0$. Lifting the residue basis and applying Nakayama gives a surjection $A_{\mathfrak m}^{l-n}\to Q_{\mathfrak m}$. It splits since $Q_{\mathfrak m}$ is projective. Its kernel has zero reduction, so Nakayama applies once more to show that it is zero. At a maximal ideal with zero residue algebra, all the localized modules vanish. Thus $Q$ is locally free of rank $l-n$.
\end{proof}
The complement in Lemma~\ref{lem:local} gives the inverse of $[P]_{\mathrm{st}}$ in $C(A)$. We also record a useful consequence: if $a\in\operatorname{Aut}_A(P)$ and $b$ is a frame, then
\begin{equation}\label{eq:aut}d(b^{-1}a_S b)=0.\end{equation}
Indeed, extend $a$ by the identity on a locally free complement of $P$. Relative to an $A$-basis of their direct sum, the resulting automorphism belongs to $\GL_l(A)$. Relative to the combined frames, it is conjugate over $B$ to this integral matrix. Conjugation by an invertible matrix preserves $d$ by \eqref{eq:mult}, and an identity block contributes zero. This proves \eqref{eq:aut}.

\section{The group of triples}\label{sec:triples}
Consider triples $(P,b,x)$, where $P$ is locally free of rank $n$, $b:B^n\to P_S$ is a frame, and $x\in D(A)$. At a fixed rank, identify $(P,b,x)$ with $(P',b',x')$ if there is an $A$-isomorphism $h:P\to P'$ for which
\begin{equation}\label{eq:triple}x=x'+d((b')^{-1}h_S b).\end{equation}
We also allow stabilization by a triple $(F_r,\mathrm{id},0)$. More precisely, two triples are equivalent if they admit a comparison of the form \eqref{eq:triple} after stabilization to a common rank. This is an equivalence relation: two successive comparisons can be stabilized to the same intermediate rank, and the matrix term for their composite is the sum of the two matrix terms. Taking inverses changes the sign of the matrix term.

Write $E(A)$ for the resulting set, and $\langle P,b,x\rangle$ for a class. Addition is defined by direct sum of modules and frames and addition of the last coordinates. Relation \eqref{eq:mult} gives compatibility with the equivalence, and permutations of blocks have class zero by \eqref{eq:integral}. Thus addition is commutative and associative, with neutral element the zero-rank triple. To construct an inverse, choose $a:P\oplus Q\to F_l$ an isomorphism and a frame $c$ on $Q$. Put $W=a_S(b\oplus c)$. Then
\[
\langle P,b,x\rangle+\langle Q,c,d(W)-x\rangle
=\langle F_l,\mathrm{id},0\rangle=0.
\]
In particular, $E(A)$ is an abelian group.

There is a short exact sequence
\begin{equation}\label{eq:E}
0\longrightarrow D(A)\xrightarrow{e}E(A)\xrightarrow{q_0}C(A)\longrightarrow 0,
\end{equation}
where $e(x)=\langle 0,\mathrm{id},x\rangle$ and $q_0(\langle P,b,x\rangle)=[P]_{\mathrm{st}}$. To see injectivity of $e$, note that a stabilized comparison of two zero-rank triples can only use an invertible matrix over $A$, which has class zero. Surjectivity of $q_0$ follows from the existence of frames. If $q_0(\langle P,b,x\rangle)=0$, choose an isomorphism $a:P\oplus F_r\to F_l$. Then \eqref{eq:triple} gives
\[
\langle P,b,x\rangle=e\bigl(x-d(a_S(b\oplus\mathrm{id}))\bigr).
\]
Since $q_0e=0$, this proves exactness.

\section{The homomorphism from presentations}
For a presentation \eqref{eq:presentation}, define
\begin{equation}\label{eq:t}
t(U)=\langle P,b,d(i_S b)\rangle.
\end{equation}
Changing the frame from $b$ to $bW$ adds $d(W)$ to the last coordinate, exactly as required by \eqref{eq:triple}. The same relation handles a change of source by isomorphism. A change of free target by an $A$-automorphism contributes zero, and adding an identity summand has no effect.

\subsection*{Independence of the presentation}
Let $p:F_n\to U$ and $p':F_m\to U$ be two free surjections. Lift $p'$ through $p$ to obtain $a:F_m\to F_n$ with $pa=p'$. Then
\[
(p,p')(x,y)=p(x+ay).
\]
The triangular automorphism $(x,y)\mapsto(x+ay,y)$ identifies the kernel inclusion for the sum map with the inclusion for $p$ stabilized by $\mathrm{id}_{F_m}$. Reversing the roles of the two maps gives the analogous comparison for $p'$. Thus \eqref{eq:t} is independent of the chosen presentation. The same argument shows that the kernel of any finite free surjection onto an object of $\T$ is projective and locally free of the rank of its free source: it becomes so after adding a free summand, which can be removed using the residue cancellation and lifting argument of Lemma~\ref{lem:local}.

\subsection*{Additivity}
Suppose $0\to U\xrightarrow{a}V\xrightarrow{c}W\to0$ is exact, with $U,W\in\T$. Choose presentation maps $i:P\to F_n$, $j:Q\to F_m$ and quotient maps $p,p'$, respectively. Lift $p'$ to $l:F_m\to V$. Since $clj=0$, there is a unique $z:Q\to U$ with $az=lj$. As $Q$ is projective, we can choose $f:Q\to F_n$ satisfying $pf=-z$. These maps give an exact sequence
\[
0\longrightarrow P\oplus Q
\xrightarrow{\left(\begin{smallmatrix}i&f\\0&j\end{smallmatrix}\right)}
F_n\oplus F_m\xrightarrow{(ap,l)}V\longrightarrow0.
\]
The last map is surjective, by lifting first to $W$ and then correcting in $U$. If $(x,y)$ is in its kernel, then $y=jv$ for some unique $v\in Q$; subtracting $(fv,jv)$ leaves an element of $i(P)\oplus0$. Injectivity of the first map follows from that of $i$ and $j$. In particular, $\T$ is extension-closed.

Choose frames $b,b'$ for $P,Q$, and write $I=i_Sb$, $J=j_Sb'$ and $L=f_Sb'$. The matrix of the localized inclusion factors as
\[
\begin{pmatrix}I&L\\0&J\end{pmatrix}
=\begin{pmatrix}1&0\\0&J\end{pmatrix}
 \begin{pmatrix}1&L\\0&1\end{pmatrix}
 \begin{pmatrix}I&0\\0&1\end{pmatrix}.
\]
The middle matrix is a product of elementary matrices over $B$. Their classes are zero: after adjoining an identity coordinate, $E_{rs}(u)$ is the commutator of $E_{rk}(u)$ and $E_{ks}(1)$ for distinct $r,s,k$, using the convention $XYX^{-1}Y^{-1}$. Relation \eqref{eq:mult} annihilates commutators of invertible matrices. Consequently the class of the localized inclusion is $d(I)+d(J)$. This proves $t(V)=t(U)+t(W)$, so \eqref{eq:t} induces a homomorphism $t:G(\T)\to E(A)$.

\section{The inverse homomorphism}
For composable injections $f:X\to Y$ and $g:Y\to Z$, there is a short exact sequence
\begin{equation}\label{eq:composition}
0\longrightarrow Y/f(X)\xrightarrow{g}Z/gf(X)\longrightarrow Z/g(Y)\longrightarrow0.
\end{equation}
Write $c(f)=[\coker f]$ when the cokernel belongs to $\T$. Whenever all three cokernels in \eqref{eq:composition} belong to $\T$, we have $c(gf)=c(g)+c(f)$.

Let $P$ be locally free of rank $n$ and let $u:P_S\to B^n$ be injective. Clearing denominators on finitely many generators gives $s\in S$ such that $su$ restricts to a map $P\to F_n$. This restricted map is injective because $P$, as a summand of a free module, embeds into $P_S$. Define
\begin{equation}\label{eq:v}
v(P,u)=c(su)-c(sI_n).
\end{equation}
Both cokernels belong to $\T$. Replacing $s$ by $rs$, with $r\in S$, adds $c(rI_n)$ to both terms by \eqref{eq:composition}. Two choices of denominator can be compared using their product. This proves independence of $s$. A common denominator also shows that $v$ is additive under direct sums. Precomposing with a localized isomorphism defined over $A$ does not change $v$.

For an injective matrix $M$ over $B$ of size $n$, put $w_0(M)=v(F_n,M)$. Choose denominators $r,s$ for $M,u$ respectively. The equality $(rM)(su)=rsMu$ and \eqref{eq:composition} give
\begin{equation}\label{eq:action}
v(P,Mu)=w_0(M)+v(P,u).
\end{equation}
Here the scalar correction is additive because $c(rsI_n)=c(rI_n)+c(sI_n)$. In particular $w_0(MN)=w_0(M)+w_0(N)$; direct-sum additivity follows from \eqref{eq:v}, and $w_0$ vanishes on $\GL_n(A)$. Hence $w_0$ induces the homomorphism $w:D(A)\to G(\T)$ appearing in Theorem~\ref{thm:sequence}.

Now define
\[
z(\langle P,b,x\rangle)=v(P,b^{-1})+w(x).
\]
To check that this is independent of the triple, suppose \eqref{eq:triple} holds and set $W=(b')^{-1}h_S b$. Then
\[
v(P',(b')^{-1})=v(P,Wb^{-1})=w(d(W))+v(P,b^{-1}).
\]
Together with $x=x'+d(W)$, this yields the desired equality. Stabilization makes no difference since $v(F_r,\mathrm{id})=0$. Direct-sum additivity shows that $z$ is a homomorphism.

We finish by checking the two compositions. On a generator $[U]$ of $G(\T)$ with presentation injection $i$, relation \eqref{eq:action} gives
\[
zt([U])=v(P,b^{-1})+w(d(i_Sb))=v(P,i_S)=[U],
\]
where the final equality uses denominator $1$ in \eqref{eq:v}. Conversely, the scalar corrections in \eqref{eq:v} cancel under $t$: for any injective matrix $M$ and any framed module $(P,b)$,
\[
t(w(d(M)))=e(d(M)),\qquad t(v(P,b^{-1}))=\langle P,b,0\rangle.
\]
For the first equality the matrices of the two maps defining $w$ are $sM$ and $sI_n$. For the second, the map $sb^{-1}$ has matrix $sI_n$ relative to the frame $b$; subtracting the free scalar term gives the stated triple. These identities prove $tz=\mathrm{id}_{E(A)}$. Therefore $t$ and $z$ are inverse isomorphisms. Transporting \eqref{eq:E} across them proves Theorem~\ref{thm:sequence}.

\section{Comparison of classes and cancellation}
\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Since $t$ is an isomorphism, equality of the classes of two quotients is equivalent to a stabilized comparison of the form \eqref{eq:triple}. Once an isomorphism $h:P\to Q$ of the stabilized sources is chosen, use $h_Sb$ as the frame of $Q$. The correction term in \eqref{eq:triple} then vanishes, giving precisely \eqref{eq:criterion}. Replacing $b$ by $bW$ adds the same class $d(W)$ to both sides. Replacing $h$ by $ha$ with $a\in\operatorname{Aut}_A(P)$ changes the right-hand side by $d(b^{-1}a_Sb)=0$, by \eqref{eq:aut}. This also establishes the independence of the test.
\end{proof}

\subsection*{The integer case}
When $A=R=\mathbb Z$, every locally free module is free, so $C(A)=0$, and $B=\mathbb Q$. Absolute determinant induces an isomorphism from $D(A)$ to the multiplicative group $\mathbb Q_{>0}$. Indeed, rational row reduction expresses an invertible matrix as a product of elementary matrices, permutation matrices and diagonal matrices. The first two kinds have zero class; a diagonal matrix contributes the sum of the classes of its entries, with a sign change contributing zero. The map $q\mapsto d((q))$ for positive rationals is the inverse of absolute determinant. Thus $[\mathbb Z/2\mathbb Z]$ and $[\mathbb Z/3\mathbb Z]$ correspond to $2$ and $3$ and are unequal, as anticipated in the introduction.

\begin{corollary}\label{cor:cancel}
Let $d=\dim\Max R<\infty$. Suppose $p:F_n\to U$ and $q:F_n\to V$ are surjections with $U,V\in\T$, $[U]=[V]$ and $n>d$. Then $\ker p\cong\ker q$ as $A$-modules.
\end{corollary}
\begin{proof}
Write $K=\ker p$ and $L=\ker q$. By the independence-of-presentation argument, both are locally free of rank $n$. Theorem~\ref{thm:comparison} gives $K\oplus F_r\cong L\oplus F_r$ for some $r$. Alternatively, the ordinary projective Grothendieck group suffices to obtain this stable isomorphism. The assignment $[U]\mapsto[F_n]-[K]$ in $K_0(A)$ is independent of the presentation and additive by the same sum-map and triangular-presentation arguments used above. Thus $[K]=[L]$ in $K_0(A)$; adding a common projective summand and then its complement gives the stable isomorphism.

Apply Baidya's cancellation theorem \cite[Corollary 6.4]{Baidya}, using its regular module $N=A$, with the modules denoted there by $P$ and $M$ both equal to our $K$. The endomorphism algebra of the regular right module is finite over $R$, and the regular module is finitely presented. The space $Y=\Max R\cap\Supp_R A$ is closed in $\Max R$, hence Noetherian and of dimension at most $d$. For every $\mathfrak m\in Y$, the module $K_{\mathfrak m}\cong A_{\mathfrak m}^n$ contains $1+\dim Y$ copies of $A_{\mathfrak m}$ as a direct summand. Moreover, $K$ is finite projective and the common summand $F_r$ is a finite sum of copies of $N$. The hypotheses of the cited corollary are therefore satisfied. Cancelling $F_r$ gives $K\cong L$.
\end{proof}

\subsection*{Literal equality of kernels}
If the equality sign in the printed part (b) means equality as submodules of the common source, the answer is negative. Consider the maps $\mathbb Z^2\to\mathbb Z/2\mathbb Z$ given by reducing the first and the second coordinate modulo $2$. They have identical targets but distinct kernels $2\mathbb Z\oplus\mathbb Z$ and $\mathbb Z\oplus2\mathbb Z$.

Even the existence of an automorphism of the common source carrying one kernel to the other is not guaranteed. Take surjections from $\mathbb Z^2$ onto $\mathbb Z/4\mathbb Z$ and $(\mathbb Z/2\mathbb Z)^2$. The exact sequence with middle term $\mathbb Z/4\mathbb Z$ and both end terms $\mathbb Z/2\mathbb Z$ shows that the two targets have the same class. An automorphism carrying one kernel to the other would induce an isomorphism of the quotients, which is impossible since their exponents differ. Both examples have rank $2>\dim\Max\mathbb Z=1$.

In summary, the matrix description and the comparison criterion answer part (a). The kernel-isomorphism interpretation of part (b) is a consequence of existing cancellation theory, while the assertion of literal equality is disproved by the examples above.

\end{document}